\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{$p$-adic Integers and Hensel's Lemma in Lean~4: An Inverse-Limit Formalization over the Core Library}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{PadicHensel.lean}, namespace \texttt{PadicHensel}, 2{,}136 lines, 93{,}746 bytes, 146 theorems) of the ring $\mathbb{Z}_p$ of $p$-adic integers and Hensel's lemma for lifting simple polynomial roots. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---we machine-check: (i)~elementary number-theoretic foundations including a self-contained extended Euclidean B\'ezout identity, Euclid's lemma, and inductive lifting of modular inverses modulo $p^{n+1}$; (ii)~the inverse-limit construction of $\mathbb{Z}_p$ as coherent sequences $a : \mathbb{N} \to \mathbb{N}$ satisfying $a(n) < p^{n+1}$ and $a(n+1) \bmod p^{n+1} = a(n)$, together with base-$p$ digit expansions; (iii)~all commutative ring axioms packaged in a standalone \texttt{CommRing} structure; (iv)~canonical injective ring-homomorphism embeddings $\mathbb{N} \hookrightarrow \mathbb{Z}_p$ and $\mathbb{Z} \hookrightarrow \mathbb{Z}_p$; (v)~exact divisibility characterizations by $p^k$ in terms of both residues and base-$p$ digits, accompanied by an explicit shift quotient; (vi)~the $p$-adic valuation $v_p : \mathbb{Z}_p \to \mathbb{N} \cup \{\infty\}$, its multiplicativity $v_p(xy) = v_p(x) + v_p(y)$, the ultrametric inequality $v_p(x + y) \ge \min(v_p(x), v_p(y))$, and strong equality when $v_p(x) \ne v_p(y)$; (vii)~the integral domain property ($xy = 0 \implies x = 0 \lor y = 0$), the characterization of units ($\mathrm{IsUnit}(x) \iff \mathrm{digit}(x, 0) \ne 0 \iff v_p(x) = 0$), and the discrete valuation ring factorization $x = u p^k$; (viii)~formal polynomials over $\mathbb{Z}_p$, their formal derivative, congruence preservation, and a first-order Taylor expansion $f(a+h) = f(a) + f'(a)h + Q h^2$; (ix)~Hensel's lemma for simple polynomial roots in both general modulus ($p^{k+1}$) and standard ($\bmod\, p$) forms via quadratically convergent Newton--Raphson iteration; and (x)~concrete verified witnesses: both square roots of $-1$ in $\mathbb{Z}_5$ (with exact residue classification), both square roots of $2$ in $\mathbb{Z}_7$, and the non-existence of $\sqrt{2}$ and $\sqrt{-1}$ in $\mathbb{Z}_3$. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (29 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using \texttt{propext} and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
The ring $\mathbb{Z}_p$ of $p$-adic integers, constructed as the inverse limit $\varprojlim_n \mathbb{Z}/p^{n+1}\mathbb{Z}$, bridges modular arithmetic and non-Archimedean analysis \cite{koblitz1984,gouvea2020,neukirch1999}. Its signature tool, Hensel's lemma \cite{hensel1908}, lifts simple roots of polynomial congruences modulo $p$ uniquely to exact roots in $\mathbb{Z}_p$ via a non-Archimedean analogue of Newton's method.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{PadicHensel.lean}, namespace \texttt{PadicHensel}). Every definition, algebraic axiom, valuation law, Newton-iteration invariant, and concrete arithmetic witness is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library. No external libraries, \texttt{sorry}s, \texttt{native\_decide} calls, \texttt{unsafe} blocks, or custom axioms appear anywhere in the file. The complete verification transcript and \texttt{\#print axioms} audit for 30 key declarations are recorded verbatim in \texttt{anc/verification.log}.

\section{Number-Theoretic Foundations}
\label{sec:nt}

We define primality directly on $\mathbb{N}$ by
\[
\mathrm{IsPrime}(p) :\Longleftrightarrow 2 \le p \;\land\; \forall d \in \mathbb{N},\; d \mid p \implies d = 1 \lor d = p,
\]
and certify $\mathrm{IsPrime}(p)$ for $p \in \{2, 3, 5, 7\}$ by exhaustive bounded divisor checking (\texttt{isPrime\_2}, \texttt{isPrime\_3}, \texttt{isPrime\_5}, \texttt{isPrime\_7}). A typeclass wrapper \texttt{PrimeFact p} carries primality for optional arithmetic notation.

To keep the development independent of Mathlib and of unexported integer gcd lemmas, we prove B\'ezout's identity directly via strong induction on the Euclidean remainder (\texttt{bezout\_nat}):
\[
\forall a, b \in \mathbb{N},\; \exists u, v \in \mathbb{Z},\; \gcd(a, b) = au + bv.
\]
From \texttt{bezout\_nat} we deduce Euclid's lemma (\texttt{IsPrime.dvd\_mul}: $p \mid ab \implies p \mid a \lor p \mid b$), non-vanishing of products modulo $p$ (\texttt{IsPrime.mul\_mod\_ne\_zero}), and existence of modular inverses modulo $p$ (\texttt{IsPrime.exists\_mod\_inv\_prime}). Lifting an inverse from modulus $p^{n+1}$ to $p^{n+2}$ proceeds explicitly: given $ab = 1 + k p^{n+1}$, set $r = (p - k \bmod p) \bmod p$, $t = (br) \bmod p$, and $b' = b + p^{n+1} t$; then $k + at \equiv k + (ab)r \equiv k + r \equiv 0 \pmod{p}$, yielding $ab' \equiv 1 \pmod{p^{n+2}}$ (\texttt{IsPrime.exists\_mod\_inv\_pow}). Uniqueness of reduced inverses in $[0, m)$ is proved in \texttt{mod\_inv\_unique}.

We also establish right additive cancellation modulo $m$ (\texttt{add\_right\_cancel\_mod}) and basic congruence lemmas (\texttt{add\_mod\_congr}, \texttt{mul\_mod\_congr}, \texttt{mod\_pow\_mod\_of\_le}), which power the coherence proofs for $\mathbb{Z}_p$.

\section{Inverse-Limit Construction and Base-$p$ Digits}
\label{sec:zp}

\begin{definition}[$p$-adic Integers]
For any $p \in \mathbb{N}$, the type \texttt{Zp p} consists of a sequence $a : \mathbb{N} \to \mathbb{N}$ satisfying
\begin{enumerate}
\item \emph{Reducedness} (\texttt{lt\_pow}): $\forall n \in \mathbb{N},\; a(n) < p^{n+1}$;
\item \emph{Coherence} (\texttt{coh}): $\forall n \in \mathbb{N},\; a(n+1) \bmod p^{n+1} = a(n)$.
\end{enumerate}
\end{definition}

Extensionality (\texttt{Zp.ext}) states that $x = y$ iff $x.a(n) = y.a(n)$ for all $n$. By induction on $m$, coherence extends to all pairs $n \le m$ (\texttt{Zp.coh\_le}): $x.a(m) \bmod p^{n+1} = x.a(n)$, so vanishing propagates downward ($x.a(m) = 0 \implies x.a(n) = 0$ for $n \le m$, \texttt{Zp.a\_eq\_zero\_of\_le}).

We define the $n$-th base-$p$ digit by
\[
x.\mathrm{digit}(n) := \lfloor x.a(n) / p^n \rfloor.
\]
We prove that every digit satisfies $x.\mathrm{digit}(n) < p$ (\texttt{Zp.digit\_lt}), that $x.a(0) = x.\mathrm{digit}(0)$ (\texttt{Zp.a\_zero\_eq\_digit\_zero}), that the recurrence $x.a(n+1) = x.a(n) + p^{n+1} x.\mathrm{digit}(n+1)$ holds (\texttt{Zp.a\_succ\_eq\_add\_digit}), and that $x.a(n) = 0$ iff $x.\mathrm{digit}(i) = 0$ for all $i \le n$ (\texttt{Zp.a\_eq\_zero\_iff\_digits\_zero}).

\section{Commutative Ring Structure and Canonical Embeddings}
\label{sec:ring}

Because the formalization imports no Mathlib hierarchy, we define a standalone record \texttt{CommRing R} containing \texttt{zero}, \texttt{one}, \texttt{add}, \texttt{neg}, \texttt{mul}, and all twelve commutative ring axioms. For any prime $p$ (with witness \texttt{hp : IsPrime p}), we define on \texttt{Zp p}:
\begin{align*}
(\mathrm{zero}).a(n) &= 0, &
(\mathrm{one}).a(n) &= 1, \\
(\mathrm{add}\,x\,y).a(n) &= (x.a(n) + y.a(n)) \bmod p^{n+1}, &
(\mathrm{neg}\,x).a(n) &= (p^{n+1} - x.a(n)) \bmod p^{n+1}, \\
(\mathrm{mul}\,x\,y).a(n) &= (x.a(n) \cdot y.a(n)) \bmod p^{n+1}, &
\mathrm{sub}\,x\,y &= \mathrm{add}\,x\,(\mathrm{neg}\,y).
\end{align*}
Using \texttt{add\_right\_cancel\_mod} for the coherence of negation and modular congruence lemmas for addition and multiplication, we verify every axiom and package the result as \texttt{Zp.zpCommRing : CommRing (Zp p)}. Derived identities include \texttt{zero\_mul}, \texttt{mul\_zero}, \texttt{neg\_unique}, \texttt{neg\_neg}, \texttt{neg\_add}, \texttt{neg\_mul}, \texttt{mul\_neg}, \texttt{sub\_self}, \texttt{sub\_eq\_zero\_iff}, \texttt{eq\_add\_sub}, \texttt{one\_ne\_zero}, additive cancellation, and exponent laws for \texttt{npow}.

We define canonical embeddings $\mathrm{ofNat} : \mathbb{N} \to \mathbb{Z}_p$ via $k \mapsto (n \mapsto k \bmod p^{n+1})$ and $\mathrm{ofInt} : \mathbb{Z} \to \mathbb{Z}_p$ via
\[
(\mathrm{ofInt}\,z).a(n) := \bigl(z \bmod p^{n+1}\bigr).\mathrm{toNat},
\]
where $\bmod$ is Lean's Euclidean integer remainder satisfying $0 \le z \bmod p^{n+1} < p^{n+1}$.

\begin{theorem}[Canonical Embedding $\mathbb{Z} \hookrightarrow \mathbb{Z}_p$]
The map \texttt{ofInt} agrees with \texttt{ofNat} on $\mathbb{N}$ (\texttt{ofInt\_ofNat}), preserves $0$, $1$, addition (\texttt{ofInt\_add}), negation (\texttt{ofInt\_neg}), subtraction (\texttt{ofInt\_sub}), multiplication (\texttt{ofInt\_mul}), and natural-number powers (\texttt{ofInt\_pow}), and is injective (\texttt{ofInt\_injective}).
\end{theorem}
\begin{proof}[Proof sketch]
All homomorphism laws follow pointwise from the cast identity $((\mathrm{ofInt}\,z).a(n) : \mathbb{Z}) = z \bmod p^{n+1}$ (\texttt{ofInt\_a\_cast}) and Euclidean remainder compatibility with integer arithmetic. For injectivity, if $\mathrm{ofInt}\,x = \mathrm{ofInt}\,y$, then $d = x - y$ satisfies $p^{n+1} \mid |d|$ for all $n$. Since $m < p^{m+1}$ for all $m \in \mathbb{N}$ and $p \ge 2$, taking $n = |d|$ forces $|d| = 0$, hence $x = y$.
\end{proof}

\section{Divisibility, $p$-adic Valuation, and Units}
\label{sec:val}

Define divisibility in $\mathbb{Z}_p$ by \texttt{Dvd hp x y} $:\iff \exists q \in \mathbb{Z}_p,\; y = x q$. Whenever $x.a(n) = 0$ for all $n < k$, the shifted sequence \texttt{divPowP hp x k} with component $\lfloor x.a(n + k) / p^k \rfloor$ is coherent and gives an exact quotient with $x = p^k q$. This yields complete characterizations of divisibility by $p^k$:

\begin{theorem}[Divisibility by $p^k$]
For all $x, y \in \mathbb{Z}_p$ and $k, n \in \mathbb{N}$:
\begin{enumerate}
\item (\texttt{pow\_p\_dvd\_iff\_a\_zero}) $p^k \mid x \iff \forall m < k,\; x.a(m) = 0$.
\item (\texttt{pow\_p\_succ\_dvd\_iff}) $p^{k+1} \mid x \iff x.a(k) = 0$.
\item (\texttt{pow\_p\_dvd\_iff\_digits\_zero}) $p^k \mid x \iff \forall m < k,\; x.\mathrm{digit}(m) = 0$.
\item (\texttt{p\_dvd\_iff\_digit\_zero}) $p \mid x \iff x.\mathrm{digit}(0) = 0$.
\item (\texttt{pow\_p\_succ\_dvd\_sub\_iff}) $p^{n+1} \mid (x - y) \iff x.a(n) = y.a(n)$.
\item (\texttt{eq\_iff\_forall\_pow\_p\_dvd\_sub}) $x = y \iff \forall m \in \mathbb{N},\; p^{m+1} \mid (x - y)$.
\end{enumerate}
\end{theorem}

To define the $p$-adic valuation, we introduce \texttt{WithTopNat} ($\mathbb{N} \cup \{\infty\}$ with constructors \texttt{finite n} and \texttt{top}), equipped with a total order, addition (with $\infty$ absorbing), and minimum. By the classical least-element principle on $\mathbb{N}$ (\texttt{exists\_least\_nonzero}), every nonzero $x \in \mathbb{Z}_p$ has a unique least index $k$ with $x.a(k) \ne 0$. We define \texttt{val hp x} to be \texttt{top} if $x = 0$ and \texttt{finite k} otherwise, establishing \texttt{val\_eq\_top\_iff} ($v_p(x) = \infty \iff x = 0$) and \texttt{val\_eq\_finite\_iff} ($v_p(x) = k \iff x.a(k) \ne 0 \land \forall i < k,\; x.a(i) = 0$).

\begin{theorem}[Valuation, Ultrametric Law, Integral Domain, and Units]
For all $x, y \in \mathbb{Z}_p$ and $k \in \mathbb{N}$:
\begin{enumerate}
\item (\texttt{finite\_le\_val\_iff\_pow\_p\_dvd}) $k \le v_p(x) \iff p^k \mid x$.
\item (\texttt{val\_neg}, \texttt{val\_one}, \texttt{val\_p\_pow}) $v_p(-x) = v_p(x)$, $v_p(1) = 0$, and $v_p(p^k) = k$.
\item (\texttt{val\_mul}) $v_p(xy) = v_p(x) + v_p(y)$.
\item (\texttt{val\_add\_ge\_min}) $\min(v_p(x), v_p(y)) \le v_p(x + y)$.
\item (\texttt{val\_add\_eq\_min\_of\_ne}) If $v_p(x) \ne v_p(y)$, then $v_p(x + y) = \min(v_p(x), v_p(y))$.
\item (\texttt{mul\_eq\_zero}) $\mathbb{Z}_p$ is an integral domain: $xy = 0 \implies x = 0 \lor y = 0$.
\item (\texttt{isUnit\_iff\_a0\_ne\_zero}, \texttt{isUnit\_iff\_digit0\_ne\_zero}, \texttt{isUnit\_iff\_val\_eq\_zero})
\[
\mathrm{IsUnit}(x) \iff x.a(0) \ne 0 \iff x.\mathrm{digit}(0) \ne 0 \iff v_p(x) = 0.
\]
\item (\texttt{eq\_unit\_mul\_p\_pow}) Every nonzero $x \in \mathbb{Z}_p$ factors as $x = u p^k$ with $\mathrm{IsUnit}(u)$ and $v_p(x) = k$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof sketch]
For \texttt{val\_mul}, if $x, y \ne 0$ have least nonzero indices $i, j$, then \texttt{eq\_pow\_p\_mul\_of\_least\_nonzero} writes $x = p^i u$ and $y = p^j v$ with $u.a(0) \ne 0$ and $v.a(0) \ne 0$. By Euclid's lemma (\texttt{IsPrime.mul\_mod\_ne\_zero}), $(uv).a(0) \ne 0$, so $(xy).a(i+j) = p^{i+j} (uv).a(0) \ne 0$ while all earlier residues vanish. The ultrametric inequality follows immediately from \texttt{finite\_le\_val\_iff\_pow\_p\_dvd} and closure of divisibility under addition; strict equality when $v_p(x) \ne v_p(y)$ follows by applying the inequality to $a = (a+b) + (-b)$. The integral domain property is an immediate corollary of \texttt{val\_mul} and \texttt{val\_eq\_top\_iff}. For units, when $x.a(0) \ne 0$, \texttt{IsPrime.exists\_mod\_inv\_pow} supplies a reduced inverse $b_n < p^{n+1}$ at every level $n$, and uniqueness (\texttt{mod\_inv\_unique}) guarantees coherence $b_{n+1} \bmod p^{n+1} = b_n$, assembling $x^{-1} \in \mathbb{Z}_p$ (\texttt{invOfA0NeZero}).
\end{proof}

\section{Formal Polynomials and Hensel's Lemma}
\label{sec:hensel}

We represent polynomials over $\mathbb{Z}_p$ as coefficient lists \texttt{Poly p := List (Zp p)} evaluated via Horner's rule (\texttt{polyEval}), with formal derivative \texttt{polyDeriv} defined through the shifted multiplier \texttt{derivAux hp k}. A short induction proves the linearity identity
\[
(\mathrm{derivAux}\,(k+1)\,g)(a) = g(a) + (\mathrm{derivAux}\,k\,g)(a)
\]
(\texttt{polyEval\_derivAux\_succ}), which yields the Horner product rule $(c + X g)'(a) = g(a) + a g'(a)$ (\texttt{polyEval\_deriv\_cons}).

\begin{lemma}[First-Order Taylor Expansion and Congruence]
For every polynomial $f \in \mathbb{Z}_p[X]$ and all $a, b, h \in \mathbb{Z}_p$:
\begin{enumerate}
\item (\texttt{poly\_taylor}) There exists $Q \in \mathbb{Z}_p$ such that
\[
f(a + h) = f(a) + f'(a) h + Q h^2.
\]
\item (\texttt{poly\_eval\_congr}) If $p^k \mid (a - b)$, then $p^k \mid (f(a) - f(b))$.
\item (\texttt{polyEval\_a\_congr}) If $a.a(n) = b.a(n)$, then $f(a).a(n) = f(b).a(n)$.
\end{enumerate}
\end{lemma}
\begin{proof}
By structural induction on $f$. For $f(X) = c + X g(X)$, applying the inductive hypothesis $g(a+h) = g(a) + g'(a)h + Q h^2$ and the product rule gives $f(a+h) = f(a) + f'(a)h + Q' h^2$ with $Q' = g'(a) + (a + h)Q$. Setting $h = a - b$ yields $f(a) - f(b) = h(f'(b) + Q h)$, giving (2) and (3).
\end{proof}

When $f'(a).a(0) \ne 0$, the element $f'(a)$ is a unit in $\mathbb{Z}_p$, so we define the Newton--Raphson step (\texttt{newtonStep}):
\[
T(a) := a - f(a) \cdot f'(a)^{-1}.
\]

\begin{lemma}[Quadratic Convergence of Newton Iteration (\texttt{newtonStep\_spec})]
Suppose $k \ge 1$, $p^k \mid f(a)$, and $f'(a).a(0) \ne 0$. Set $a' = T(a)$. Then:
\begin{enumerate}
\item $p^k \mid (a' - a)$;
\item $f'(a').a(0) = f'(a).a(0)$;
\item $p^{2k} \mid f(a')$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $h = -f(a) f'(a)^{-1}$, so $a' = a + h$ and $p^k \mid h$. Hence $a'.a(0) = a.a(0)$, giving (2) by \texttt{polyEval\_a\_congr}. By \texttt{poly\_taylor}, $f(a+h) = f(a) + f'(a)h + Q h^2 = Q h^2$ since $f'(a)h = -f(a)$. Because $p^k \mid h$, we obtain $p^{2k} \mid h^2$ and hence $p^{2k} \mid Q h^2$.
\end{proof}

Iterating $a_{n+1} = T(a_n)$ from $a_0$ defines \texttt{newtonSeq}.

\begin{theorem}[Hensel's Lemma (\texttt{hensel\_lemma\_pow}, \texttt{hensel\_lemma})]
Let $p$ be prime, $f \in \mathbb{Z}_p[X]$, $a_0 \in \mathbb{Z}_p$, and $k \in \mathbb{N}$. If $p^{k+1} \mid f(a_0)$ and $f'(a_0).a(0) \ne 0$, then there exists a unique $r \in \mathbb{Z}_p$ such that $f(r) = 0$ and $p^{k+1} \mid (r - a_0)$. In particular (taking $k = 0$), if $f(a_0).a(0) = 0$ and $f'(a_0).a(0) \ne 0$, there exists a unique $r \in \mathbb{Z}_p$ with $f(r) = 0$ and $r.a(0) = a_0.a(0)$.
\end{theorem}
\begin{proof}
By induction (\texttt{newtonSeq\_inv}), $f'(a_n).a(0) = f'(a_0).a(0) \ne 0$ and $p^{n+k+1} \mid f(a_n)$ for all $n$, since $n + k + 2 \le 2(n + k + 1)$. Consequently $a_{n+1}.a(n+k) = a_n.a(n+k)$ (\texttt{newtonSeq\_step\_a\_eq}). Define the limit $r \in \mathbb{Z}_p$ diagonally by $r.a(n) := a_n.a(n)$. Coherence holds because
\[
r.a(n+1) \bmod p^{n+1} = a_{n+1}.a(n) = a_{n+1}.a(n+k) \bmod p^{n+1} = a_n.a(n+k) \bmod p^{n+1} = r.a(n).
\]
By induction $a_m.a(k) = a_0.a(k)$ for all $m$, so $r.a(k) = a_k.a(k) = a_0.a(k)$, i.e.\ $p^{k+1} \mid (r - a_0)$. For every $n$, \texttt{polyEval\_a\_congr} gives $f(r).a(n) = f(a_n).a(n) = 0$ (as $p^{n+k+1} \mid f(a_n)$), so $f(r) = 0$.

For uniqueness, suppose $s \in \mathbb{Z}_p$ also satisfies $f(s) = 0$ and $p^{k+1} \mid (s - a_0)$. Put $h = s - r$, so $s = r + h$. By \texttt{poly\_taylor},
\[
0 = f(s) = f(r) + f'(r)h + Q h^2 = h\bigl(f'(r) + Qh\bigr).
\]
Since $\mathbb{Z}_p$ is an integral domain (\texttt{mul\_eq\_zero}), either $h = 0$ (so $s = r$) or $f'(r) + Qh = 0$. The latter is impossible because $h.a(0) = 0$ implies $(f'(r) + Qh).a(0) = f'(r).a(0) = f'(a_0).a(0) \ne 0$.
\end{proof}

Note that the formalization defines its own \texttt{ExistsUnique} predicate (without Mathlib) to state uniqueness cleanly.

\section{Concrete Verified Witnesses}
\label{sec:witnesses}

We define the quadratic polynomial \texttt{polyX2Sub hp c := [-c, 0, 1]} representing $X^2 - c$, prove $f(r) = 0 \iff r^2 = c$ (\texttt{polyX2Sub\_root\_iff}) and $f'(x) = 2x$ (\texttt{polyDeriv\_X2Sub\_eval}), and apply Hensel's lemma and residue exhaustion to certify all four canonical examples:
\begin{itemize}
\item \textbf{Square roots of $-1$ in $\mathbb{Z}_5$:} Since $2^2 \equiv 3^2 \equiv -1 \pmod{5}$ and $2\cdot 2, 2\cdot 3 \not\equiv 0 \pmod{5}$, Hensel's lemma yields unique lifts with $r_1.a(0) = 2$ (\texttt{exists\_unique\_sqrt\_neg\_one\_Z5\_mod2}) and $r_2.a(0) = 3$ (\texttt{exists\_unique\_sqrt\_neg\_one\_Z5\_mod3}), which are distinct (\texttt{exists\_two\_distinct\_sqrts\_neg\_one\_Z5}). Exhausting residues mod~$5$ proves every root has $r.a(0) \in \{2, 3\}$ (\texttt{sqrt\_neg\_one\_Z5\_mod\_cases}), completely classifying the roots of $X^2 + 1$ in $\mathbb{Z}_5$.
\item \textbf{Square roots of $2$ in $\mathbb{Z}_7$:} Since $3^2 \equiv 4^2 \equiv 2 \pmod{7}$ and $2\cdot 3, 2\cdot 4 \not\equiv 0 \pmod{7}$, Hensel's lemma yields unique lifts with $r.a(0) = 3$ (\texttt{exists\_unique\_sqrt\_two\_Z7\_mod3}) and $r.a(0) = 4$ (\texttt{exists\_unique\_sqrt\_two\_Z7\_mod4}).
\item \textbf{Non-existence of $\sqrt{2}$ and $\sqrt{-1}$ in $\mathbb{Z}_3$:} Because squares modulo~$3$ lie in $\{0, 1\}$, neither $r^2 = 2$ nor $r^2 = -1$ has any solution in $\mathbb{Z}_3$ (\texttt{not\_exists\_sqrt\_two\_Z3}, \texttt{not\_exists\_sqrt\_neg\_one\_Z3}).
\end{itemize}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{PadicHensel.lean} (2{,}136 lines, 93{,}746 bytes, 146 theorems) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{admit}, zero \texttt{native\_decide}, zero \texttt{unsafe}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 29 depend on \texttt{[propext, Classical.choice, Quot.sound]} and 1 (\texttt{Zp.ext}) depends only on \texttt{[propext, Quot.sound]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
B\'ezout's identity & \texttt{bezout\_nat} & \texttt{propext, Classical.choice, Quot.sound} \\
Euclid's lemma & \texttt{IsPrime.dvd\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Modular inverse lifting & \texttt{IsPrime.exists\_mod\_inv\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{Z}_p$ extensionality & \texttt{Zp.ext} & \texttt{propext, Quot.sound} \\
General coherence & \texttt{Zp.coh\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Commutative ring instance & \texttt{Zp.zpCommRing} & \texttt{propext, Classical.choice, Quot.sound} \\
Embedding additivity & \texttt{Zp.ofInt\_add} & \texttt{propext, Classical.choice, Quot.sound} \\
Embedding multiplicativity & \texttt{Zp.ofInt\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Embedding injectivity & \texttt{Zp.ofInt\_injective} & \texttt{propext, Classical.choice, Quot.sound} \\
$p^k \mid x$ (residue form) & \texttt{Zp.pow\_p\_dvd\_iff\_a\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
$p^k \mid x$ (digit form) & \texttt{Zp.pow\_p\_dvd\_iff\_digits\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
$p \mid x$ (zeroth digit) & \texttt{Zp.p\_dvd\_iff\_digit\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
Valuation vs.\ divisibility & \texttt{Zp.finite\_le\_val\_iff\_pow\_p\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
Valuation multiplicativity & \texttt{Zp.val\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
Ultrametric inequality & \texttt{Zp.val\_add\_ge\_min} & \texttt{propext, Classical.choice, Quot.sound} \\
Strong ultrametric equality & \texttt{Zp.val\_add\_eq\_min\_of\_ne} & \texttt{propext, Classical.choice, Quot.sound} \\
Integral domain & \texttt{Zp.mul\_eq\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
Unit characterization & \texttt{Zp.isUnit\_iff\_digit0\_ne\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
DVR factorization & \texttt{Zp.eq\_unit\_mul\_p\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
First-order Taylor lemma & \texttt{Zp.poly\_taylor} & \texttt{propext, Classical.choice, Quot.sound} \\
Polynomial congruence & \texttt{Zp.poly\_eval\_congr} & \texttt{propext, Classical.choice, Quot.sound} \\
Newton step convergence & \texttt{Zp.newtonStep\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Hensel's lemma ($\bmod\, p^{k+1}$) & \texttt{Zp.hensel\_lemma\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Hensel's lemma ($\bmod\, p$) & \texttt{Zp.hensel\_lemma} & \texttt{propext, Classical.choice, Quot.sound} \\
$\sqrt{-1} \in \mathbb{Z}_5$ ($r \equiv 2$) & \texttt{Zp.exists\_unique\_sqrt\_neg\_one\_Z5\_mod2} & \texttt{propext, Classical.choice, Quot.sound} \\
Two distinct $\sqrt{-1} \in \mathbb{Z}_5$ & \texttt{Zp.exists\_two\_distinct\_sqrts\_neg\_one\_Z5} & \texttt{propext, Classical.choice, Quot.sound} \\
Root cases for $X^2+1$ in $\mathbb{Z}_5$ & \texttt{Zp.sqrt\_neg\_one\_Z5\_mod\_cases} & \texttt{propext, Classical.choice, Quot.sound} \\
$\sqrt{2} \in \mathbb{Z}_7$ ($r \equiv 3$) & \texttt{Zp.exists\_unique\_sqrt\_two\_Z7\_mod3} & \texttt{propext, Classical.choice, Quot.sound} \\
No $\sqrt{2} \in \mathbb{Z}_3$ & \texttt{Zp.not\_exists\_sqrt\_two\_Z3} & \texttt{propext, Classical.choice, Quot.sound} \\
No $\sqrt{-1} \in \mathbb{Z}_3$ & \texttt{Zp.not\_exists\_sqrt\_neg\_one\_Z3} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{PadicHensel.lean} (namespace \texttt{PadicHensel}; verbatim transcript in \texttt{anc/verification.log}). Totals: 29 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 1 using \texttt{[propext, Quot.sound]}, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}